\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={No remnants: the end of evaporation at a causal ceiling, and what follows for cobordism, global symmetries and weak gravity},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{No remnants: the end of evaporation at a causal ceiling, and what
follows for cobordism, global symmetries and weak gravity}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{November 2026}

\begin{document}
\maketitle
\begin{abstract}
In a flat four-space base with induced gravity, \(G\Lambda^2 = 6\pi\), a
black hole's spatial slice is one smooth embedded leaf, and the surface
gravity is the curvature of the leaf's profile at its throat, \(1/4GM\).
As the hole evaporates that curvature grows, and the base's ceiling sets
the end. The throat's curvature reaches \(\Lambda\) at
\(M_{\rm end} = 1/4G\Lambda \approx 0.058\,m_P\), where
\(T = \Lambda/2\pi\), the entropy is \(S = 1/24\) nat, and
\(M_{\rm end}/T_{\rm end} = 1/12 = -\zeta(-1)\). \(\Lambda\) cancels
from both numbers. But the hole runs out of quanta before that.
\(M = T\) already at \(2\sqrt3\,M_{\rm end}\), with \(S = \tfrac12\)
nat, and the curvature there is \(0.29\Lambda\), so the leaf never
reaches the ceiling. The last quantum carries what is left, as a final
burst, and nothing remains to be a remnant: every throat the leaf can
carry below \(2\sqrt6\,M_{\rm end}\) holds less than one nat, so there
is no room left to store information. Three swampland statements follow:

\begin{itemize}
\tightlist
\item
  cobordism is built in, since every leaf bounds a ball in \(E^4\), with
  its unique spin structure and any gauge bundle, and the top curvature
  integral is topological;
\item
  with no remnants, Banks and Dixon's argument excludes global
  symmetries;
\item
  the Reissner--Nordström leaf's vertex curvature, its surface gravity,
  vanishes at extremality, where the throat becomes infinitely deep. A
  near-extremal hole can reach the ceiling's ending only by shedding
  charge. With no remnants this requires a state with
  \(q/m\sqrt G > 1\), the weak gravity conjecture. The electron has
  \(\sqrt\alpha\,m_P/m_e = 2.0\times10^{21}\).
\end{itemize}
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.24322843}{10.5281/zenodo.24322843},
with its verification scripts (tests 305, 307, 308 and 617) and run log.
Appendix V indexes every displayed result against the check that
verifies it and discloses the use of AI systems. The author's other work
is archived at concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\textbf{What is known.} Hawking evaporation leaves open how it ends:
remnants, a final burst, or something else (Chen, Ong and Yeom 2015).
Remnants carrying unbounded information face a production problem
(Susskind 1995). In the swampland programme, black holes without
remnants are what forbid global symmetries (Banks and Dixon 1988; Banks
and Seiberg 2011; Harlow and Ooguri 2021) and motivate the weak gravity
conjecture (Arkani-Hamed, Motl, Nicolis and Vafa 2007), and the
cobordism conjecture says quantum gravity has no non-trivial cobordism
classes (McNamara and Vafa 2019).

\textbf{What is new.} In the base the end of evaporation is computed,
not assumed (Section 2), and with it three swampland conjectures become
consequences rather than inputs (Section 3). The statements rest on the
base's premises: the leaf, the wall and induced gravity with
\(G\Lambda^2 = 6\pi\) {[}W7{]}, {[}W1{]}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-end-of-evaporation}{%
\subsection{2. The end of evaporation}\label{the-end-of-evaporation}}

The surface gravity of a static metric is the curvature of the vertex of
its slice's embedded profile ({[}G1{]}, Remark 3.4). For Schwarzschild
that is \(\kappa = 1/4GM\), and \(T = \kappa/2\pi\), \(S = 4\pi GM^2\).

\textbf{Proposition 2.1 (the ending).} \emph{The vertex curvature
reaches the ceiling \(\Lambda\) at \(M_{\rm end} = 1/4G\Lambda\). There}
\[T_{\rm end} = \frac\Lambda{2\pi}, \qquad S_{\rm end} = \frac\pi{4G\Lambda^2} = \frac1{24}\ \text{nat}, \qquad
\frac{M_{\rm end}}{T_{\rm end}} = \frac{2\pi}{4G\Lambda^2} = \frac1{12} = -\zeta(-1),\]
\emph{using \(G\Lambda^2 = 6\pi\), so \(\Lambda\) cancels from both. In
Planck units \(M_{\rm end} = 1/4\sqrt{6\pi} = 0.0576\,m_P\).}
\emph{(test 617 P1)}

The \(\tfrac1{12}\) is the curvature shift \(R/6\) times the step's one
half, the same arithmetic that gives the Einstein--Hilbert rung in
{[}W1{]}.

\textbf{Proposition 2.2 (the hole runs out of quanta first).}
\emph{\(M = T\) at \(M = 1/\sqrt{8\pi G} = 2\sqrt3\,M_{\rm end}\), where
\(S = \tfrac12\) nat; and \(S = 1\) nat at \(2\sqrt6\,M_{\rm end}\). The
vertex curvature there is \(\Lambda/2\sqrt3 = 0.289\Lambda\) and
\(\Lambda/2\sqrt6 = 0.204\Lambda\).} \emph{(P2)}

So when the hole has less mass than one thermal quantum, its throat is
still well below the ceiling. The leaf never reaches the ceiling. The
last quantum carries what is left, a final burst, and nothing remains to
be a remnant. A remnant would have to hold the information the hole
swallowed, but there is no room for it. Every throat the leaf can carry
below \(2\sqrt6\,M_{\rm end}\) has \(S < 1\) nat, about one state, and
the smallest, at the ceiling, has \(\tfrac1{24}\) nat. By then the Page
curve has returned the information {[}W7{]}, and the last quantum
carries the last of it. The last step is where the semiclassical
description ends in any account. What the base adds is that the geometry
stays below the ceiling throughout, and that nothing below the last
quantum's mass can store anything.

The numbers say why. The hole never holds less than one quantum: it
reaches exactly one, at \(M = T\), and emits it. What falls below one at
that moment is the entropy counted in bits, \(S = 4\pi GM^2 = \tfrac12\)
nat \(= 0.72\) bits, general relativity's own number. So energy and
information run out together: the last quantum carries the last bit. The
throat's entropy is the inducing field's entanglement across it, the one
entropy of {[}W7{]}, so \(S < 1\) nat is the count of what the throat
can hold. \emph{(\texttt{test\_305} P5, this paper's bundle.)}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{three-swampland-statements}{%
\subsection{3. Three swampland
statements}\label{three-swampland-statements}}

\textbf{Cobordism.} Every leaf bounds a body in \(E^4\): the closed leaf
is \(S^3 = \partial B^4\). The top curvature integral
\(W_3 = 2\pi^2\chi(B^4) = 2\pi^2\) is topological, so there is no
topology change and no baby universe ({[}W7{]}, Proposition 5.1). The
structure the leaf carries bounds too. \(S^3\) has one spin structure,
since \(H^1(S^3; \mathbb Z_2) = 0\), and it extends over \(B^4\). Every
principal bundle with a compact Lie structure group is topologically
trivial over \(S^3\), since its clutching map on \(S^2\) lies in
\(\pi_2(G) = 0\), so it extends over \(B^4\) as well; a connection in
any winding sector of \(\pi_3(G)\) extends smoothly across \(B^4\) as an
instanton configuration. The leaf is smooth, so it carries no defects.
Every allowed background, with its spin structure and gauge bundles, is
null-cobordant by construction. McNamara and Vafa's conjecture is a
property of the arena. \emph{(P5)}

\textbf{No global symmetries.} Throw a global charge \(Q\) into a hole.
Nothing outside measures it, and the hole's radiation is thermal and
blind to it, so while the hole is large it radiates none of \(Q\). The
final burst is about one quantum and can carry only a bounded amount.
\(Q\) can be arbitrarily large at fixed mass, and with no remnant to
hold the rest (Proposition 2.2), it is not conserved. This is Banks and
Dixon's argument, in Banks and Seiberg's form, with Proposition 2.2 as
its input instead of an assumption. Gauge charge is different. On a
closed leaf the total gauge charge is zero by Gauss's law, since there
is no boundary for the flux to leave through, so it is not lost.

\textbf{Weak gravity.}

\textbf{Proposition 3.1.} \emph{For Reissner--Nordström,
\(f = (r - r_+)(r - r_-)/r^2\), the slice's profile has vertex curvature
\(f'(r_+)/2 = (r_+ - r_-)/2r_+^2\), the surface gravity, and it vanishes
at extremality. There the proper distance to the throat diverges:
\(\int dr/\sqrt f = \int r\,dr/(r - M) \sim M\ln\frac1{r - M}\) (here
\(G = 1\); with \(G\) restored, \(\sim GM\ln\frac1{r - GM}\)).}
\emph{(P3)}

So a hole near extremality cools toward \(T = 0\), its throat grows
without bound, and it never reaches the ending of Proposition 2.1 unless
it sheds charge. With no remnants it must be able to, which requires a
charged state with \(q/m\sqrt G > 1\), in Gaussian units with
\(q_e^2 = \alpha\) (in Heaviside--Lorentz units,
\(q/\sqrt{4\pi G}\,m > 1\), the same ratio). That is the weak gravity
conjecture, by Arkani-Hamed, Motl, Nicolis and Vafa's argument with
Proposition 2.2 in place of their assumption. The electron, taken over
from standard physics, has \(\sqrt\alpha\,m_P/m_e = 2.0\times10^{21}\)
(P4). On a closed leaf the opposite charge is on the same leaf.

The charged case has its own numbers in the base. At fixed charge the
cooling does not remove the throat's entropy: \(T \to 0\) while
\(S \to \pi q^2/G\), so a hole that kept its charge would hold that
entropy in a throat of unbounded depth, and the route to the ending
passes through discharge. The throats at the ceiling form one family:
with \(\delta = (r_+ - r_-)/r_+\) and vertex curvature
\(\kappa = \Lambda\), the temperature is \(\Lambda/2\pi\) throughout and
\(S = \delta^2/24 = -\zeta(-1)\delta^2/2\), and \(\delta = 1\) is the
neutral ending of Proposition 2.1. Mass and charge both vary along it.
\emph{(\texttt{test\_307} P5, \texttt{test\_308} P8, this paper's
bundle.)}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{scope}{%
\subsection{4. Scope}\label{scope}}

The ending uses Schwarzschild's surface gravity up to the last quanta.
The swampland statements follow by their standard arguments, with the
no-remnant result as the input those arguments need. Greybody factors,
the species count and the final burst's spectrum are outside this paper.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{summary}{%
\subsection{5. Summary}\label{summary}}

In the base a black hole's throat curvature is its surface gravity, and
the ceiling ends evaporation at \(M_{\rm end} = 1/4G\Lambda\), with
\(S = 1/24\) nat and \(M/T = 1/12 = -\zeta(-1)\). But the hole runs out
of quanta at \(2\sqrt3\,M_{\rm end}\), with its throat at
\(0.29\Lambda\), so the end is a final burst with nothing left over.
With no remnants, cobordism (built in), the absence of global symmetries
and the weak gravity conjecture follow by their standard arguments.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

\textbf{Scripts.} \texttt{test\_617\_no\_remnants.py} (Python 3, sympy,
numpy), 5 checks, all pass. The bundle also holds
\texttt{test\_305\_shannon\_and\_dyson\_on\_the\_stack.py} (13 checks),
\texttt{test\_307\_penrose\_first\_leaves\_jost\_charged\_throat\_firewall.py}
(45 checks) and \texttt{test\_308\_matrix\_rederivation\_checked.py} (40
checks), which the table cites, all passing. Its docstring registers
each check before the run. The run log is \texttt{RUN\_LOG.txt}.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Proposition 2.1 & P1 \\
Proposition 2.2 and the entropy below the last quantum & P1, P2 \\
cobordism & P5; the topological bar cited to {[}W7{]}; spin structures
and bundles on \(S^3\), standard \\
Proposition 3.1 & P3 \\
the electron's ratio & P4 \\
the last quantum carries the last bit & \texttt{test\_305} P5 (this
paper's bundle) \\
the charged throat at fixed charge; the ceiling family &
\texttt{test\_307} P5, \texttt{test\_308} P8 (this paper's bundle) \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Anthropic's Claude)
were used, under the author's direction, to derive and check results,
search the literature, draft the paper and write and run the
verification scripts. Independent reviews by ChatGPT (OpenAI) and Gemini
(Google) were checked against the scripts, and the points that held were
applied. Every claim is gated by a script here or is a cited result. All
errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  N. Arkani-Hamed, L. Motl, A. Nicolis and C. Vafa, \emph{The string
  landscape, black holes and gravity as the weakest force}, JHEP 06
  (2007) 060.
\item
  T. Banks and L. J. Dixon, \emph{Constraints on string vacua with
  space-time supersymmetry}, Nucl. Phys. B 307 (1988) 93--108.
\item
  T. Banks and N. Seiberg, \emph{Symmetries and strings in field theory
  and gravity}, Phys. Rev.~D 83 (2011) 084019.
\item
  P. Chen, Y. C. Ong and D. Yeom, \emph{Black hole remnants and the
  information loss paradox}, Phys. Rep.~603 (2015) 1--45.
\item
  D. Harlow and H. Ooguri, \emph{Symmetries in quantum field theory and
  quantum gravity}, Commun. Math. Phys. 383 (2021) 1669--1804.
\item
  J. McNamara and C. Vafa, \emph{Cobordism classes and the swampland},
  arXiv:1909.10355 (2019).
\item
  L. Susskind, \emph{Trouble for remnants}, arXiv:hep-th/9501106 (1995).
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}G1{]} \emph{Thermodynamics of a convex hypersurface in flat
  four-space: Steiner's chain as a first law, and Smarr's relation as
  the Alexandrov--Fenchel equality}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322813}{10.5281/zenodo.24322813}.
\item
  {[}W1{]} \emph{Induced gravity from one field and one wall: Newton's
  constant, the tension and the least stiffness on a stack of round
  three-spheres}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322831}{10.5281/zenodo.24322831}.
\item
  {[}W7{]} \emph{The Einstein--Rosen bridge as one smooth leaf: one
  entropy, two saddles, and no pinch-off in a flat four-space base}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322837}{10.5281/zenodo.24322837}.
\end{itemize}

\end{document}